\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype,enumitem,booktabs,needspace}
\usepackage{color}
\usepackage[colorlinks=true,allcolors=blue,linktoc=all]{hyperref}
\usepackage{fancyhdr}
\setlist[enumerate]{itemsep=2pt,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\DeclareMathOperator{\Lie}{Lie}
\DeclareMathOperator{\rank}{rank}

\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Mat}{Mat}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\UT}{UT}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\Br}{Br}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\ind}{ind}
\DeclareMathOperator{\Rep}{Rep}

\DeclareMathOperator{\codim}{codim}
\newcommand{\A}{\mathbb A}
\newcommand{\C}{\mathbb C}
\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Ga}{\mathbb G_a}
\newcommand{\PP}{\mathbb P}
\newcommand{\gfrak}{\mathfrak g}
\newcommand{\authoraddress}{\par\bigskip\noindent\textsc{Zhili College, Tsinghua University, Beijing 100084, China}\par\noindent\textit{Email address:}\enspace\href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}\par}

\hypersetup{pdftitle={Counterexamples to two further conjectures of Kac},pdfauthor={Qiyue Tang}}

\makeatletter
\let\originalparttoc\l@part
\renewcommand{\l@part}[2]{\originalparttoc{\textcolor{blue}{Part}~#1}{#2}}
\makeatother
\title{Counterexamples to two further conjectures of Kac}
\author{Qiyue Tang}
\date{1 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We give counterexamples to generalized Kac--Weisfeiler divisibility
in every positive characteristic and disprove the geometric-quotient
form of Kac's affine-cell conjecture (1983). The quiver arguments also
yield counterexamples to the cellular tree normal form conjecture of
Kinser and Weist (2019) for every nonprimitive Schur root.
\end{abstract}
\begingroup
\renewcommand{\thefootnote}{}
\begin{NoHyper}
\end{NoHyper}
\endgroup
\begingroup\small
\renewcommand{\contentsname}{\textcolor{blue}{Contents}}
\tableofcontents
\endgroup
\clearpage
\part{Generalized Kac--Weisfeiler divisibility}
\section{Introduction}

Let $k$ be an algebraically closed field of characteristic $p>0$, and let
$(\gfrak,[p])$ be a finite-dimensional restricted Lie algebra over $k$.
For $\chi\in\gfrak^*$, write
\[
 U_\chi(\gfrak)=U(\gfrak)/\bigl(x^p-x^{[p]}-\chi(x)^p1\mid x\in\gfrak\bigr).
\]
Here $U(\gfrak)$ is the universal enveloping algebra. A module for
$U_\chi(\gfrak)$ is said to have $p$-character $\chi$. Put
\begin{equation}\label{kw:kirillov}
 B_\chi(x,y)=\chi([x,y]),\qquad
 \gfrak^\chi=\{x\in\gfrak:B_\chi(x,\gfrak)=0\}.
\end{equation}
The form $B_\chi$ is alternating, so its rank is even, also when $p=2$.
The Kac--Weisfeiler divisibility formula is
\begin{equation}\label{kw:divisibility}
 p^{\frac12(\dim\gfrak-\dim\gfrak^\chi)}\mid\dim V
 \quad\text{for every simple }U_\chi(\gfrak)\text{-module }V.
\end{equation}

In 1971, Weisfeiler and Kac related irreducible modules for
completely solvable restricted Lie algebras to polarizations of
suitable linear forms \cite{kw:WK71}.
For Lie algebras of reductive groups under the standard hypotheses,
Premet proved \eqref{kw:divisibility} in 1995
\cite{kw:Premet95}. Further proofs were obtained by Premet and Skryabin
\cite{kw:PS99} and through finite $W$-algebras in
\cite{kw:Premet02}. Jantzen's account \cite{kw:Jantzen98} develops both
the general restricted theory and the reductive case.

The extension of \eqref{kw:divisibility} to Lie algebras of arbitrary
algebraic groups is attributed to Kac in \cite[\S5]{kw:CT24}.
The precise assertion considered here uses the canonical restricted
structure on $\Lie(G)$ and ranges over all smooth connected affine
algebraic groups $G$. Chaffe and Topley study this assertion for
truncated current Lie algebras and establish it for several classes
of $p$-characters \cite[\S5.2]{kw:CT24}.

The restricted Lie algebra of a Witt group has a chain of
nonzero restricted powers; see \cite[\S3.4]{kw:McNinch02}.
Evans, Fialowski, and Yang describe restricted central extensions
of Heisenberg Lie algebras in \cite[\S5]{kw:EFY24}. Their formulas
include a four-dimensional algebra with basis $x,y,z,c$, sole
nonzero basic bracket $[x,y]=z$, and restricted powers
$z^{[p]}=c$ and $x^{[p]}=y^{[p]}=c^{[p]}=0$.
The construction below realizes the same obstruction in the
canonical Lie algebra of an explicit six-dimensional smooth
unipotent group.

\begin{theorem}\label{kw:main}
For every prime $p$ and every algebraically closed field $k$ of
characteristic $p$, there exist a smooth connected unipotent algebraic
group $G$ of dimension six, a functional $\chi\in\Lie(G)^*$, and a one-dimensional simple
$U_\chi(\Lie(G))$-module $V$ such that
\[
 \rank B_\chi=2.
\]
The scheme-theoretic coadjoint stabilizer $G_\chi$ is smooth and
connected of dimension four. In particular,
\[
 p^{\frac12(\dim\Lie(G)-\dim\Lie(G)^\chi)}=p\nmid1=\dim V.
\]
One may take $G=\UT_3(W_2)$, where $W_2$ denotes the ring scheme of
$p$-typical Witt vectors with two coordinates and $\UT_3$ denotes
upper unitriangular $3\times3$ matrices.
\end{theorem}

Thus the extension to arbitrary algebraic groups fails in every
positive characteristic. The group has dimension six for every $p$;
in particular, the examples also satisfy $p>\dim G$ whenever $p\ge7$.
The polynomial group law is constructed separately for each prime.

The mechanism concerns the distinction between an ordinary
one-dimensional character $\lambda$ and its $p$-character $\chi$.
The former annihilates $[\gfrak,\gfrak]$, whereas the latter is determined
by
\[
 \chi(x)^p=\lambda(x)^p-\lambda(x^{[p]}).
\]
In the example, the derived Lie algebra is a central line whose
restricted $p$-th power is a different central line. The character
$\lambda$ is nonzero on the second line. This produces a nonzero
Kirillov form for a one-dimensional module. The group law, the
restricted Lie algebra, and the character are computed below.

\section{One-dimensional modules}

We first record the criterion behind the construction. An ideal
$\mathfrak d$ of a restricted Lie algebra is a \emph{restricted ideal}
if $x^{[p]}\in\mathfrak d$ for every $x\in\mathfrak d$.

\begin{proposition}\label{kw:criterion}
Let $\mathfrak d=[\gfrak,\gfrak]$. The following conditions are equivalent:
\begin{enumerate}[label=\textup{(\roman*)}]
 \item $\mathfrak d$ is a restricted ideal;
 \item the $p$-character of every one-dimensional $\gfrak$-module
 annihilates $\mathfrak d$;
 \item every one-dimensional $\gfrak$-module satisfies
 \eqref{kw:divisibility}.
\end{enumerate}
\end{proposition}

\begin{proof}
A one-dimensional module is specified by a linear functional
$\lambda\in\gfrak^*$ with $\lambda(\mathfrak d)=0$.
The map $x\mapsto\lambda(x)^p-\lambda(x^{[p]})$ is additive and
$p$-semilinear: the cross terms in the restricted-power addition
formula belong to $\mathfrak d$ and are killed by $\lambda$.
Since $k$ is perfect, it is the $p$-th power of a unique linear
functional $\chi$. For $z\in\mathfrak d$,
\begin{equation}\label{kw:derived-character}
 \chi(z)^p=-\lambda(z^{[p]}).
\end{equation}
Condition (i) therefore implies (ii).

If (i) fails, choose $z\in\mathfrak d$ with
$z^{[p]}\notin\mathfrak d$. A linear functional on
$\gfrak/\mathfrak d$ can be chosen to be nonzero on the image of
$z^{[p]}$. Its pullback $\lambda$ gives a one-dimensional module,
and \eqref{kw:derived-character} gives $\chi(z)\ne0$.
Thus (ii) implies (i).

Finally, $B_\chi=0$ if and only if $\chi$ annihilates
$\mathfrak d$, since $\mathfrak d$ is the linear span of the
brackets. A positive power of $p$ cannot divide the dimension one.
Consequently \eqref{kw:divisibility} holds for this module exactly
when $B_\chi=0$. This proves the equivalence with (iii).
\end{proof}

\section{The Witt group}

All Witt vectors in this part have exactly two coordinates. Define
the integral polynomial
\begin{equation}\label{kw:carry}
 C_p(s,t)=\sum_{i=1}^{p-1}\frac{1}{p}\binom pi s^it^{p-i}
 \in\mathbb Z[s,t].
\end{equation}
Each coefficient is an integer. We use the same notation for its
image in $k[s,t]$. For pairs $a=(a_0,a_1)$ and $b=(b_0,b_1)$, set
\begin{align}
 a+_Wb&=(a_0+b_0,\ a_1+b_1-C_p(a_0,b_0)),\label{kw:add}\\
 a\cdot_Wb&=(a_0b_0,\ a_0^pb_1+a_1b_0^p).\label{kw:multiply}
\end{align}
These formulas define the length-two Witt ring scheme over $k$;
see \cite[\S11j]{kw:Milne17}.

Here is a direct verification of the ring identities. Over
$\mathbb Z$, retain an additional term $p a_1b_1$ in the second
coordinate of \eqref{kw:multiply}. The ghost polynomials
\[
 w_0(a)=a_0,\qquad w_1(a)=a_0^p+pa_1
\]
then carry \eqref{kw:add} and the integral multiplication to
coordinatewise addition and multiplication. Over a polynomial ring
over $\mathbb Q$, the ghost map has the polynomial inverse
$(u,v)\mapsto(u,(v-u^p)/p)$. All ring identities follow there.
Both sides of each identity have integral coefficients, so the
identities hold over $\mathbb Z$ and remain valid after reduction
modulo $p$. The additive inverse is
\begin{equation}\label{kw:negative}
 -_Wa=(-a_0,-a_1+C_p(a_0,-a_0)).
\end{equation}
The zero and unit are $(0,0)$ and $(1,0)$, respectively.
Thus the construction is functorial in arbitrary commutative
$k$-algebras.

Let $G$ have underlying scheme $\A^6_k$, with coordinates
$(a,b,c)$ consisting of three Witt pairs. Define multiplication by
\begin{equation}\label{kw:group-law}
 (a,b,c)(a',b',c')=
 (a+_Wa',\ b+_Wb',\ c+_Wc'+_W(a\cdot_Wb')).
\end{equation}
This is the multiplication of the matrices
\[
 \begin{pmatrix}1&a&c\\0&1&b\\0&0&1\end{pmatrix}
\]
over the Witt ring scheme. It defines a group over $k$ by polynomial
formulas. Its inverse is
\begin{equation}\label{kw:inverse}
 (a,b,c)^{-1}=(-_Wa,-_Wb,-_Wc+_W(a\cdot_Wb)).
\end{equation}
In particular, $G$ is smooth, connected, affine, and six-dimensional.

\begin{lemma}\label{kw:unipotent}
The group $G$ is split unipotent.
\end{lemma}

\begin{proof}
The commutator, with convention $[g,h]=ghg^{-1}h^{-1}$, is
\begin{equation}\label{kw:group-commutator}
 [(a,b,c),(a',b',c')]
 =(0,0,a\cdot_Wb'-_W(a'\cdot_Wb)).
\end{equation}
The following closed subgroups form a normal series:
\[
 1=N_0\subset N_1\subset N_2\subset N_3
 \subset N_4\subset N_5\subset N_6=G,
\]
where the defining equations and the coordinates of the successive
additive quotients are
\begin{center}
\begin{tabular}{ccl}
\toprule
$j$&Defining equations for $N_j$&Coordinate on $N_j/N_{j-1}$\\
\midrule
1&$a=b=0,\ c_0=0$&$c_1$\\
2&$a=b=0$&$c_0$\\
3&$a_0=0,\ b=0$&$a_1$\\
4&$a_0=b_0=0$&$b_1$\\
5&$a_0=0$&$b_0$\\
6&none&$a_0$\\
\bottomrule
\end{tabular}
\end{center}
Formula \eqref{kw:group-commutator} proves normality: conjugation
changes only the central Witt coordinate, and every $N_j$ with
$j\ge2$ contains that coordinate. The first subgroup is central.
Equations \eqref{kw:add}--\eqref{kw:group-law} show that each displayed
quotient coordinate is additive and has kernel $N_{j-1}$.
Each quotient is therefore the additive group $\Ga$. This proves the assertion.
\end{proof}

\section{The restricted Lie algebra}

Put $\gfrak=\Lie(G)$. We realize $\gfrak$ as the Lie algebra of left-invariant derivations
of $k[G]$. Its canonical restricted operation is the $p$-fold iterate
of a derivation. Differentiating left translation in
\eqref{kw:group-law} gives the following basis:
\begin{align}
 X_0&=\partial_{a_0}-a_0^{p-1}\partial_{a_1},
 &X_1&=\partial_{a_1},\notag\\
 Y_0&=\partial_{b_0}-b_0^{p-1}\partial_{b_1}
       +a_0\partial_{c_0}-a_0c_0^{p-1}\partial_{c_1},
 &Y_1&=\partial_{b_1}+a_0^p\partial_{c_1},\label{kw:fields}\\
 Z_0&=\partial_{c_0}-c_0^{p-1}\partial_{c_1},
 &Z_1&=\partial_{c_1}.\notag
\end{align}
Indeed,
$\left.\partial_t C_p(s,t)\right|_{t=0}=s^{p-1}$.
For the $b'_0$ tangent direction the product $a\cdot_Wb'$ contributes
$a_0\partial_{c_0}$, while its second coordinate
$a_1(b'_0)^p$ has derivative zero. Adding the central Witt coordinates
then contributes $-a_0c_0^{p-1}\partial_{c_1}$.
For the $b'_1$ direction the product contributes
$a_0^p\partial_{c_1}$. These observations give the two $Y$-fields;
the other four follow directly from Witt addition. At the identity
their values are the six coordinate tangent vectors, so they are
a basis.

\begin{lemma}\label{kw:bracket-power}
The only nonzero bracket between the basis elements in
\eqref{kw:fields}, up to skew symmetry, is
\begin{equation}\label{kw:bracket}
 [X_0,Y_0]=Z_0.
\end{equation}
Their restricted powers are
\begin{equation}\label{kw:basis-powers}
 X_0^{[p]}=X_1,\quad Y_0^{[p]}=Y_1,\quad Z_0^{[p]}=Z_1,
 \qquad X_1^{[p]}=Y_1^{[p]}=Z_1^{[p]}=0.
\end{equation}
\end{lemma}

\begin{proof}
Put $D_b=\partial_{b_0}-b_0^{p-1}\partial_{b_1}$.
Then $Y_0=D_b+a_0Z_0$. The derivation $X_0$ commutes with
$D_b$ and $Z_0$, and $X_0(a_0)=1$, giving
\eqref{kw:bracket}. Also
\[
 [X_0,Y_1]=p a_0^{p-1}\partial_{c_1}=0.
\]
The derivations $X_1$, $\partial_{b_1}$, and $Z_1$ commute with
all six fields. The fields $D_b$ and $Z_0$ commute and annihilate
$a_0$. These identities account for every other pair and give zero.

For the restricted powers, consider
$D=\partial_s-s^{p-1}\partial_t$ on $k[s,t]$.
The iterated Leibniz rule shows that $D^p$ is a derivation, since
all intermediate binomial coefficients vanish in characteristic
$p$. Its values on the polynomial generators are
\[
 D^p(s)=0,\qquad
 D^p(t)=-\partial_s^{p-1}(s^{p-1})=-(p-1)!=1.
\]
The last equality is Wilson's congruence. Hence $D^p=\partial_t$.
This gives the assertions for $X_0$ and $Z_0$.
Because $D_b$ and $a_0Z_0$ commute,
\[
 Y_0^p=D_b^p+(a_0Z_0)^p
      =\partial_{b_1}+a_0^p\partial_{c_1}=Y_1.
\]
Finally, the $p$-fold iterate of a coordinate partial derivative
is zero on a polynomial ring in characteristic $p$: the coefficient
of the derivative of a monomial contains $p$ consecutive integers.
The two summands of $Y_1$ commute, annihilate $a_0$, and have zero
$p$-fold iterate. This proves the remaining assertions.
\end{proof}

For later use, write an arbitrary element as
\begin{equation}\label{kw:general-element}
 u=\alpha_0X_0+\alpha_1X_1+\beta_0Y_0+\beta_1Y_1
       +\gamma_0Z_0+\gamma_1Z_1.
\end{equation}
If $p$ is odd, the restricted addition formula and the centrality
of \eqref{kw:bracket} give
\begin{equation}\label{kw:odd-power}
 u^{[p]}=\alpha_0^pX_1+\beta_0^pY_1+\gamma_0^pZ_1.
\end{equation}
More explicitly, every cross term in the Jacobson formula is a
linear combination of brackets of length $p$; these vanish in a
Lie algebra of nilpotence class two when $p\ge3$.
For $p=2$, squaring the sum of the six derivations gives instead
\begin{equation}\label{kw:two-power}
 u^{[2]}=\alpha_0^2X_1+\beta_0^2Y_1+\gamma_0^2Z_1
              +\alpha_0\beta_0Z_0.
\end{equation}
Here the last term is the sole nonzero cross bracket.

\section{The module and its coadjoint orbit}

Define $\lambda\in\gfrak^*$ by
\begin{equation}\label{kw:lambda}
 \lambda(Z_1)=1,\qquad
 \lambda(X_0)=\lambda(X_1)=\lambda(Y_0)=\lambda(Y_1)
 =\lambda(Z_0)=0.
\end{equation}
Since $[\gfrak,\gfrak]=kZ_0$, the rule
$u\cdot v=\lambda(u)v$ defines a one-dimensional $\gfrak$-module
$V=k$. For the element \eqref{kw:general-element}, formulas
\eqref{kw:odd-power} and \eqref{kw:two-power} both give
\begin{equation}\label{kw:character-check}
 \lambda(u)^p-\lambda(u^{[p]})
 =\gamma_1^p-\gamma_0^p=(\gamma_1-\gamma_0)^p.
\end{equation}
Thus $V$ has $p$-character
\begin{equation}\label{kw:chi}
 \chi=Z_1^*-Z_0^*,
\end{equation}
where the stars denote the dual basis. The module is simple because
it is one-dimensional. Equation \eqref{kw:character-check} verifies
all defining relations of $U_\chi(\gfrak)$.

By \eqref{kw:bracket}, the only nonzero basic value of $B_\chi$,
up to skew symmetry, is
\[
 B_\chi(X_0,Y_0)=-1.
\]
The span of $X_0,Y_0$ therefore contributes an invertible alternating
$2\times2$ block, and
\begin{equation}\label{kw:radical}
 \gfrak^\chi=\langle X_1,Y_1,Z_0,Z_1\rangle_k,
 \qquad\rank B_\chi=2.
\end{equation}
The required divisor is therefore $p$, whereas $\dim V=1$.

We finish by determining the group stabilizer. From
\eqref{kw:group-law} and \eqref{kw:inverse}, conjugation is
\[
 (a,b,c)(a',b',c')(a,b,c)^{-1}
   =(a',b',c'+_W(a\cdot_Wb')-_W(a'\cdot_Wb)).
\]
Its differential gives
\begin{align}
 \Ad(a,b,c)X_0&=X_0-b_0Z_0,
 &\Ad(a,b,c)X_1&=X_1-b_0^pZ_1,\notag\\
 \Ad(a,b,c)Y_0&=Y_0+a_0Z_0,
 &\Ad(a,b,c)Y_1&=Y_1+a_0^pZ_1,\label{kw:adjoint}\\
 \Ad(a,b,c)Z_0&=Z_0,
 &\Ad(a,b,c)Z_1&=Z_1.\notag
\end{align}
The stabilizer equations obtained by applying \eqref{kw:chi} are
$a_0=b_0=a_0^p=b_0^p=0$. Their ideal is $(a_0,b_0)$, so
\[
 G_\chi=\{a_0=b_0=0\}\cong\A^4_k
\]
as schemes. This is the subgroup $N_4$ above. The homomorphism
$G\to\Ga^2$, $(a,b,c)\mapsto(a_0,b_0)$, has kernel $G_\chi$.
Use the coadjoint action $(g\cdot\chi)(u)=\chi(\Ad(g^{-1})u)$.
In the dual coordinates ordered as
$(X_0,X_1,Y_0,Y_1,Z_0,Z_1)$, formula \eqref{kw:adjoint} gives
\[
 (a,b,c)\cdot\chi=(-b_0,b_0^p,a_0,-a_0^p,-1,1).
\]
The first and third entries recover $b_0,a_0$; all entries are
polynomials in these coordinates. This identifies the quotient with
the orbit as schemes. Consequently
$G\cdot\chi\cong\A^2_k$. The stabilizer is smooth and connected,
and Theorem~\ref{kw:main} follows.

The derived Lie algebra and the Lie algebra of the derived group
display the obstruction explicitly:
\[
 [\gfrak,\gfrak]=kZ_0,\qquad
 \Lie([G,G])=kZ_0\oplus kZ_1.
\]
Indeed, \eqref{kw:group-commutator} takes every value in the central
copy of $W_2$, by setting $a=(1,0)$ and varying $b'$.
The first space is not preserved by the restricted power,
since $Z_0^{[p]}=Z_1$. Proposition~\ref{kw:criterion} explains the
failure of divisibility directly from this fact.

\bigskip
\part{Affine cells for quivers}
\section{Introduction}

For a finite quiver $Q$ without loops and a dimension vector $\alpha$,
let $a_{Q,\alpha}(q)$ count the isomorphism classes of absolutely
indecomposable representations over the finite field $\mathbb F_q$.
Kac related indecomposable dimension vectors to the positive roots
of the associated root system in \cite{qc:Kac80}. In
\cite{qc:Kac83} he proved the polynomial nature of
$a_{Q,\alpha}(q)$ and proposed a geometric explanation of its
coefficients. His Conjecture~2 predicts that these coefficients are
nonnegative. Crawley--Boevey and Van den Bergh proved this positivity
for indivisible dimension vectors in \cite{qc:CBVdB04}; Hausel,
Letellier, and Rodriguez--Villegas proved it in general in
\cite{qc:HLRV13}.

Kac's Conjecture~3, stated in 1983, asks for a decomposition of the
indecomposable isomorphism classes into locally closed affine cells,
with the number of cells of each dimension prescribed by
$a_{Q,\alpha}(q)$ \cite[\S1.15]{qc:Kac83}. The preceding construction
in \cite[\S1.9]{qc:Kac83} uses finite invariant partitions and
Rosenlicht geometric quotients. We use the following precise
geometric-quotient formulation: the indecomposable representation
locus has a finite invariant locally closed partition whose pieces
have affine spaces as geometric quotients. This also encompasses
finite Rosenlicht partitions whose quotient varieties each have a
finite affine-cell decomposition.

An affine cell may also be specified by an actual algebraic family
of representations with pairwise nonisomorphic fibers. Kinser and
Weist develop this formulation in \cite{qc:KW19}. Their
Conjecture~4.11 asserts the existence of a cellular tree normal form
for every root. Each such form consists of finitely many actual
affine-space families, and each family separates isomorphism
classes. Their discussion of Kac's conjecture also explains the
absence of a canonical variety structure on the full set of
indecomposable classes \cite[\S1.1]{qc:KW19}.

We give counterexamples to both formulations. All varieties and
representations in this part are over $\C$. We write $\Gm$ for
the multiplicative group and $\PP^r$ for projective $r$-space.
A variety is a reduced
separated scheme of finite type over $\C$. Locally closed inverse
images are given their reduced induced structures. For an algebraic
group $G$ acting on $X$, a geometric quotient $q:X\to Y$ means a surjective invariant morphism whose geometric
fibers are the orbits, whose topology is the quotient topology, and
whose structure sheaf satisfies
$\mathcal O_Y=(q_*\mathcal O_X)^G$.

Let $Q_m$ be the quiver with two vertices and $m$ arrows from the
first vertex to the second. Put
\[
 R=\Rep(Q_m,(2,2))=\Mat_2(\C)^m,\qquad
 G=\GL_2(\C)\times\GL_2(\C).
\]
The action is $(g,h)\cdot(A_j)_j=(hA_jg^{-1})_j$. Write
$R_{\mathrm{ind}}$ for the constructible subset of indecomposable
representations.

\begin{theorem}\label{qc:quotient-main}
For every $m\ge4$, there is no finite partition
\[
 R_{\mathrm{ind}}=\coprod_{i=1}^s X_i
\]
into $G$-invariant locally closed subvarieties for which geometric
quotients $X_i\to\A^{n_i}$ exist. Consequently, the
geometric-quotient form of Kac's 1983 affine-cell conjecture is false.
\end{theorem}

For the second result, a representation is a \emph{brick} if its
endomorphism ring is $\C$. A dimension vector $\alpha$ is a
\emph{Schur root} if it has a brick representation. Write
\[
 h=\gcd\{\alpha_i:\alpha_i>0\}.
\]
It is \emph{nonprimitive} if $h>1$. An actual family of
$Q$-representations over a variety $T$ consists of a vector bundle
$E_i$ of rank $\alpha_i$ at each vertex and a bundle homomorphism
$E_i\to E_j$ for each arrow $i\to j$. The family is
\emph{separating} if its fibers at distinct closed points of $T$
are nonisomorphic.

\begin{theorem}\label{qc:families-main}
Let $Q$ be a finite quiver and let $\alpha$ be a nonprimitive Schur
root. Finitely many separating actual families over varieties cannot
cover all brick isomorphism classes of dimension $\alpha$.
In particular, they cannot cover all indecomposable classes of that
dimension, and the cellular tree normal form conjecture of Kinser
and Weist \cite[Conjecture~4.11]{qc:KW19} is false for $\alpha$.
\end{theorem}

The two proofs use the Brauer obstruction to descending a generic
representation. King constructed moduli spaces of semistable
representations in \cite{qc:King94}. Reineke and Schr\"oer computed
Brauer groups of several stable quiver moduli spaces and established
the resulting obstruction to tautological representations
\cite{qc:RS17}. Scavia subsequently proved that the index of the
generic gerbe for a Schur root is $h$
\cite[Proposition~7.5]{qc:Scavia20}. 

For Theorem~\ref{qc:quotient-main}, we compute the generic Brauer
class directly as a division quaternion algebra. We also construct
finitely many families of nonstable indecomposables of dimension at
most $3m-5$. The stable quotient has dimension $4m-7$. These two
dimensions force the nonstable boundary in a hypothetical dense
affine cell to have codimension at least two. Brauer purity then
gives the contradiction. Theorem~\ref{qc:families-main} follows
from the generic index and a degree argument for separating families.

\section{Stability and geometric quotients}

The locus $R_{\mathrm{ind}}$ is constructible. For each proper
nonzero dimension split $(2,2)=\delta+\varepsilon$, block direct
sums followed by change of bases give a morphism to $R$ from the
product of $G$ and the two smaller representation spaces. The
images of these finitely many morphisms are precisely the
decomposable locus. Chevalley's theorem makes their union
constructible, and its complement is $R_{\mathrm{ind}}$.

A subrepresentation of $A=(A_j)_j\in R$ is a pair of subspaces
$V'\subseteq\C^2$ and $W'\subseteq\C^2$ such that
$A_jV'\subseteq W'$ for every $j$. We call $A$ semistable if
\begin{equation}\label{qc:stability}
 \dim V'\le\dim W'
\end{equation}
for every subrepresentation, and stable if the inequality is strict
for every nonzero proper subrepresentation. These conventions fix
the sign of the stability weight. Denote the corresponding open
subsets of $R$ by $R^{\mathrm{ss}}$ and $R^{\mathrm{st}}$.

\begin{lemma}\label{qc:ind-semistable}
Every indecomposable representation in $R$ is semistable. A
semistable representation is nonstable exactly when it has a
subrepresentation of dimension $(1,1)$.
\end{lemma}

\begin{proof}
The possible dimension pairs violating \eqref{qc:stability} are
$(1,0)$, $(2,0)$, and $(2,1)$. In the first case a line in the
source is killed by every arrow; choosing a complementary source
line splits off a source simple representation. In the second case
every arrow is zero. In the third case all arrow images lie in one
target line; a complementary target line is a target simple direct
summand. Each case is decomposable. Among nonzero proper dimension
pairs satisfying \eqref{qc:stability}, equality is possible only
for $(1,1)$. This proves both assertions.
\end{proof}

The stable locus is nonempty. Indeed, take
\begin{equation}\label{qc:stable-example}
 A_0=I_2,\qquad
 A_1=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\qquad
 A_2=\begin{pmatrix}0&1\\1&0\end{pmatrix},
\end{equation}
and set all remaining arrows equal to zero. The identity arrow
implies \eqref{qc:stability}. A subrepresentation of dimension
$(1,1)$ would give a common invariant line of $A_1$ and $A_2$.
The invariant lines of $A_1$ are its two coordinate lines, and
$A_2$ interchanges them. Hence no such line exists.

Every stable representation has only scalar endomorphisms. To see
this, let $f$ be an endomorphism, choose an eigenvalue $\lambda$ on
the direct sum of its vertex spaces, and put $f'=f-\lambda I$.
If $f'\ne0$, its nonzero proper kernel and image are
subrepresentations. Stability assigns a strictly negative value of
$\dim V'-\dim W'$ to each, whereas their dimension vectors sum to
$(2,2)$. This is impossible. Thus $f=\lambda I$.

Put $\Delta=\{(tI_2,tI_2):t\in\Gm\}$ and $P=G/\Delta$.
The stable quotient theorem in geometric invariant theory, applied
to King's construction \cite[\S\S2--5]{qc:King94}, gives
\begin{equation}\label{qc:moduli}
 \pi:R^{\mathrm{ss}}\longrightarrow M^{\mathrm{ss}},\qquad
 \pi^{\mathrm{st}}:R^{\mathrm{st}}\longrightarrow M^{\mathrm{st}}.
\end{equation}
Here $M^{\mathrm{st}}$ is open in $M^{\mathrm{ss}}$, its preimage
is exactly $R^{\mathrm{st}}$, and $\pi^{\mathrm{st}}$ is a
$P$-torsor in the \'etale topology. The effective action is free
because the stabilizers in $G$ are exactly $\Delta$; the free
stable-quotient theorem gives the torsor assertion. Smoothness
descends along this torsor. Since $R^{\mathrm{st}}$ is a nonempty
open subset of affine space, $M^{\mathrm{st}}$ is smooth and
irreducible, and
\begin{equation}\label{qc:stable-dimension}
 N:=\dim M^{\mathrm{st}}=4m-\dim P=4m-7.
\end{equation}

\begin{lemma}\label{qc:descent}
Let $q:X\to Y$ be a geometric quotient. Every invariant morphism
$f:X\to Z$ to a variety descends uniquely to a morphism
$\bar f:Y\to Z$.
\end{lemma}

\begin{proof}
The orbit-fiber condition defines $\bar f$ on points. For an affine
open subset $W\subseteq Z$, the subset $f^{-1}(W)$ is invariant,
open, and saturated for $q$. The quotient topology makes
$q(f^{-1}(W))$ open in $Y$. On this open set the pullbacks of
regular functions on $W$ are invariant regular functions on
$f^{-1}(W)$, so the structure-sheaf condition for a geometric
quotient descends them to regular functions. These functions define
the required morphism to $W$: every defining relation for an affine
embedding of $W$ holds after the surjective pullback and hence holds
on $Y$. The resulting local morphisms agree on overlaps because
their composites with the surjective map $q$ agree. They glue to
$\bar f$, and surjectivity also gives uniqueness.
\end{proof}

\begin{lemma}\label{qc:degree-one}
Let $f:T\to S$ be a morphism of complex varieties that is injective
on closed points. Then $f$ is quasi-finite. If $T$ and $S$ are
irreducible and $f$ is dominant, then
$\C(T)=\C(S)$ through the induced field inclusion.
\end{lemma}

\begin{proof}
A positive-dimensional fiber of a finite-type morphism would, by
the fiber-dimension theorem after restriction to its image, give a
positive-dimensional fiber over a closed point. A positive-dimensional
complex variety has infinitely many closed points. This contradicts
injectivity, so all fibers are zero-dimensional and $f$ is
quasi-finite. In the dominant irreducible case the function-field
extension is finite and is separable because the characteristic is
zero. On suitable nonempty open subsets the map is finite \'etale
of degree $d=[\C(T):\C(S)]$: one can localize an affine model to
make generators integral, and then invert the discriminant.
Every closed fiber there has $d$ distinct points. Injectivity gives
$d=1$, proving the assertion.
\end{proof}

\section{Families of nonstable indecomposables}

\begin{proposition}\label{qc:boundary-families}
There are finitely many varieties $T_j$ and regular maps
$F_j:T_j\to R_{\mathrm{ind}}\setminus R^{\mathrm{st}}$ such that
their images meet every nonstable indecomposable orbit and
\[
 \dim T_j\le3m-5.
\]
Here a map to the indicated constructible locus means a morphism to
$R$ with image in that locus.
\end{proposition}

\begin{proof}
By Lemma~\ref{qc:ind-semistable}, a nonstable indecomposable has a
subrepresentation of dimension $(1,1)$. Choose bases adapted to it.
The arrow matrices are
\begin{equation}\label{qc:extension-matrices}
 A_j=\begin{pmatrix}a_j&e_j\\0&b_j\end{pmatrix},
 \qquad 0\le j\le m-1.
\end{equation}
Both vectors $a=(a_j)_j$ and $b=(b_j)_j$ are nonzero. If $a=0$,
the first source line is a common kernel and splits off. If $b=0$,
all images lie in the first target line and a target simple splits
off. The nonzero vectors $a,b$ specify stable $(1,1)$
representations, with isomorphism classes $[a],[b]\in\PP^{m-1}$.
Indeed, a nonzero $(1,1)$ representation has no subrepresentation
of dimension $(1,0)$, so every nonzero proper subrepresentation
has dimension $(0,1)$ and satisfies the strict stability inequality.

For fixed representatives $a,b$, changing a lift of the quotient
basis vector at the source by $s$ times the subobject basis vector
adds $sa$ to $e$. Changing its target lift by $t$ times the
subobject basis vector subtracts $tb$. Thus extension classes are
exactly
\begin{equation}\label{qc:extension-space}
 \Ext^1(b,a)=\C^m/(\C a+\C b).
\end{equation}
This identification can also be checked directly: a class is zero
precisely when the two lift changes make every $e_j$ zero, which
splits \eqref{qc:extension-matrices}; all changes of lifts have the
displayed form. The extension class for an indecomposable is
nonzero. Rescaling either stable factor multiplies the class by a
nonzero scalar, so its projective class suffices to cover the
isomorphism classes of the middle terms.

Every nonzero extension here is indecomposable.
A direct summand of a semistable representation of total weight
zero must have weight zero, since it and its complement satisfy
\eqref{qc:stability}. A decomposition of a representation of
dimension $(2,2)$ therefore consists of two stable $(1,1)$
representations. A nonzero morphism between stable $(1,1)$
representations is an isomorphism: its two scalar components must
both be nonzero, and the arrow equations then make their arrow
vectors proportional. An embedding of either stable factor into
such a direct sum consequently splits. This would make the
extension class zero, a contradiction. Extensions of semistable
objects of weight zero are semistable, as follows by intersecting
a subrepresentation with the subobject and taking its image in the
quotient, then adding their two inequalities. These observations
justify the claimed image of each family constructed below.

First suppose $[a]\ne[b]$. The base
\[
 (\PP^{m-1}\times\PP^{m-1})\setminus\operatorname{diag}
\]
has dimension $2m-2$, where $\operatorname{diag}$ denotes the
diagonal. Use the finite standard affine cover to
normalize a nonzero coordinate of each vector to one. Refine by
the nonvanishing of one of the $2\times2$ minors of the two-column
matrix $(a\ b)$. On such a chart the two corresponding coordinates
can be eliminated from an extension vector by a unique linear
combination of $a,b$. Cramer's rule expresses the elimination
coefficients regularly because the chosen minor is invertible.
Thus \eqref{qc:extension-space} has regular representatives with
two specified coordinates zero and $m-2$ free coordinates.

Cover the projective space of these nonzero extension classes by
its $m-2$ standard charts. On each chart set one free coordinate
equal to one. The remaining $m-3$ coordinates, together with the
base chart, form a variety $T_j$, and
\eqref{qc:extension-matrices} gives a regular family on it. Its
dimension is at most
\[
 (2m-2)+(m-3)=3m-5.
\]
All choices of normalizing coordinates, minors, and projective
charts are finite, and they cover all distinct-factor extensions.

If $[a]=[b]$, choose equal normalized representatives $a=b$.
The base is $\PP^{m-1}$, of dimension $m-1$. Eliminating the
coordinate at which $a$ is normalized makes
\eqref{qc:extension-space} a trivial vector bundle of rank $m-1$
on that chart. Normalizing one of its nonzero coordinates leaves
$m-2$ extension parameters. The resulting finite families have
dimension at most
\[
 (m-1)+(m-2)=2m-3\le3m-5.
\]
They cover all equal-factor nonsplit extensions and complete the
construction.
\end{proof}

\section{The generic quaternion algebra}

An Azumaya algebra on a variety is a sheaf of algebras which becomes
a matrix algebra after an \'etale cover. Its Brauer class is zero
when it is an endomorphism algebra of a vector bundle; equivalence
after tensoring with such endomorphism algebras defines the Brauer
group $\Br$. Over a field, a central simple algebra is a matrix
algebra over a unique central division algebra. The degree of that
division algebra is the \emph{index} of the Brauer class.

The action of $G$ on the endomorphisms of the source space is
conjugation by its first factor. Common scalar matrices act
trivially, so this action factors through $P$. Descent along the
torsor in \eqref{qc:moduli} therefore gives an Azumaya algebra
$\mathcal A$ of degree two on $M^{\mathrm{st}}$. Put
\[
 \beta=[\mathcal A]\in\Br(M^{\mathrm{st}})[2],\qquad
 K=\C(M^{\mathrm{st}}).
\]
The notation $[2]$ means the subgroup killed by two. The class of
a degree-two Azumaya algebra belongs to this subgroup, as follows
from the central extension defining a $\PGL_2$-torsor; see
\cite[\S2]{qc:RS17}.

\begin{proposition}\label{qc:quaternion}
The generic fiber $\mathcal A_K$ is a division quaternion algebra.
In particular, $\beta_K\ne0$.
\end{proposition}

\begin{proof}
On the nonempty invariant open subset $\det A_0\ne0$, identify
the source and target using $A_0$. The remaining arrows become
\[
 B=A_0^{-1}A_1,\quad C=A_0^{-1}A_2,\quad
 D_r=A_0^{-1}A_{r+2}\quad(1\le r\le m-3).
\]
Their residual change of bases is simultaneous conjugation.
Define
\begin{align}
 u&=\tr B,& v&=\tr C,&
 x&=B-\tfrac u2 I_2,& y&=C-\tfrac v2 I_2,\notag\\
 a&=\tfrac12\tr(x^2),& c&=\tr(xy),&
 d&=\tfrac12\tr(y^2)-\tfrac{c^2}{4a}.\label{qc:coordinates}
\end{align}
Work on the open subset $ad\ne0$ and put
$z=y-\frac{c}{2a}x$. For a traceless $2\times2$ matrix,
Cayley--Hamilton gives $x^2=\frac12\tr(x^2)I_2$.
Applying this identity to $x+y$ and subtracting the identities for
$x$ and $y$ gives $xy+yx=cI_2$. It follows that
\begin{equation}\label{qc:quaternion-relations}
 x^2=aI_2,\qquad z^2=dI_2,\qquad xz=-zx.
\end{equation}
Indeed, substituting $z=y-cx/(2a)$ gives the anticommutator zero,
and gives $z^2=y^2-c^2 I_2/(4a)$.

The matrices $I_2,x,z,xz$ are linearly independent. Over a field
containing a square root $s$ of $a$, diagonalize $x$ as
$\operatorname{diag}(s,-s)$. The anticommutator relation forces
the diagonal entries of $z$ to be zero, and $z^2=dI_2$ forces the
product of its off-diagonal entries to equal $d\ne0$.
The matrices $I_2,x$ then span the diagonal matrices, while
$z,xz$ are independent off-diagonal matrices. They form a basis
of $\Mat_2$. Consequently each additional arrow has a unique
expansion
\begin{equation}\label{qc:extra-matrices}
 D_r=t_{r0}I_2+t_{r1}x+t_{r2}z+t_{r3}xz.
\end{equation}
Taking traces after left multiplication by $I_2,x,z,xz$ gives
\begin{align}
 t_{r0}&=\frac{\tr(D_r)}2,&
 t_{r1}&=\frac{\tr(xD_r)}{2a},\notag\\
 t_{r2}&=\frac{\tr(zD_r)}{2d},&
 t_{r3}&=-\frac{\tr(xzD_r)}{2ad}.\label{qc:trace-coefficients}
\end{align}
Here $x,z,xz$ have trace zero, their mixed trace products vanish,
and $(xz)^2=-adI_2$, by \eqref{qc:quaternion-relations}.
These formulas make the coefficients regular on the chosen open
subset and conjugation invariant.

We next verify the function field explicitly. The parameters
\begin{equation}\label{qc:field}
 u,v,a,c,d,\quad
 t_{rj}\quad(1\le r\le m-3,\ 0\le j\le3)
\end{equation}
are algebraically independent. For arbitrary complex values with
$ad\ne0$, choose $s^2=a$ and set
\[
 x=\begin{pmatrix}s&0\\0&-s\end{pmatrix},\qquad
 z=\begin{pmatrix}0&1\\d&0\end{pmatrix},\qquad
 y=z+\frac{c}{2a}x.
\]
Recover $B=x+uI_2/2$, $C=y+vI_2/2$, and the $D_r$ by
\eqref{qc:extra-matrices}. These matrices realize every such
parameter tuple. They are stable: $I_2,x,z,xz$ span all matrices,
so $B,C$ have no common invariant line, and the identity first
arrow excludes every positive-weight subrepresentation.
Thus no polynomial relation among \eqref{qc:field} is possible.

Any two tuples having the same parameters are conjugate.
Diagonalize $x$ as above. Writing
$z=\bigl(\begin{smallmatrix}0&r\\s'&0\end{smallmatrix}\bigr)$,
we have $rs'=d\ne0$. Conjugation by
$\operatorname{diag}(r^{-1},1)$ makes the upper-right entry one
and the lower-left entry $d$. Interchanging the eigenvectors
handles the other choice of square root of $a$; another diagonal
conjugation again gives the same normalized matrix. The matrices
$B,C,D_r$ are determined by the parameters once $x,z$ are fixed.

The invariant coordinates therefore give a dominant morphism from
the corresponding open subset of $M^{\mathrm{st}}$ to
\[
 \A^2\times\Gm\times\A^1\times\Gm
       \times\A^{4(m-3)}
\]
which is injective on closed points. Its coordinate functions are
regular on this open subset, by invariant descent. By
Lemma~\ref{qc:degree-one} its function-field extension has degree
one. We obtain
\begin{equation}\label{qc:invariant-field}
 K=\C(u,v,a,c,d,t_{rj}).
\end{equation}
The matrices $x,z$ are equivariant rational sections of the source
endomorphism algebra, so they descend to elements of
$\mathcal A_K$. The four independent sections above form a
$K$-basis. Hence
\[
 \mathcal A_K=(a,d)_K
   =K\langle x,z\rangle/(x^2-a,\ z^2-d,\ xz+zx).
\]

Put $E=\C(u,v,a,c,t_{rj})$, so $K=E(d)$. The element $a$ is
not a square in either $E$ or $K=E(d)$: its valuation at the prime
$a$ in each rational function field is one, whereas a square has
even valuation.
Thus $E(\sqrt a)$ is a quadratic field extension of $E$.
For a nonzero Laurent series in $E(\sqrt a)((d))$, its norm to
$E((d))$ has even $d$-valuation. In fact, if its first nonzero
term is $b d^n$, the first term of its norm is
$\operatorname{Nm}_{E(\sqrt a)/E}(b)d^{2n}$, with nonzero coefficient.
Consequently $d$ is not a norm from $K(\sqrt a)$ to $K$.

To see directly that this implies division, write a quaternion as
$q=r_0+r_1x+r_2z+r_3xz$. Its conjugate, obtained by changing the
signs of the last three terms, satisfies
\begin{align*}
 q\bar q
 &=r_0^2-ar_1^2-d(r_2^2-ar_3^2)\\
 &=\operatorname{Nm}(r_0+r_1\sqrt a)-d\operatorname{Nm}(r_2+r_3\sqrt a).
\end{align*}
Here $\operatorname{Nm}$ is the norm of $K(\sqrt a)/K$. If this expression is
zero and $(r_2,r_3)\ne(0,0)$, division by its nonzero norm would
express $d$ as a norm, a contradiction. If $(r_2,r_3)=(0,0)$,
the norm of $r_0+r_1\sqrt a$ is zero only when $r_0=r_1=0$.
Thus every nonzero $q$ has nonzero norm and inverse
$\bar q/(q\bar q)$. The quaternion algebra is a division algebra
of degree two. Its Brauer class is therefore nonzero.
\end{proof}

\section{Exclusion of affine geometric quotients}

We use the following form of Brauer purity. If $U\subseteq\A^n$
is open and its complement has codimension at least two, then
\begin{equation}\label{qc:purity}
 \Br(\A^n)[2]\xrightarrow{\ \sim\ }\Br(U)[2],
 \qquad \Br(\A^n)[2]=0.
\end{equation}
Both assertions hold over $\C$; they follow from purity and
homotopy invariance for the Brauer group. The exact versions needed
here are recorded in \cite[Propositions~2.4 and~2.5]{qc:RS17}.
The codimension refers to the entire closed complement of $U$.

\begin{proof}[Proof of Theorem~\ref{qc:quotient-main}]
Suppose such a finite partition and quotients
$q_i:X_i\to C_i=\A^{n_i}$ exist. By
Lemma~\ref{qc:ind-semistable}, each $X_i$ lies in
$R^{\mathrm{ss}}$. Lemma~\ref{qc:descent} applied to
$\pi|_{X_i}$ gives a morphism
\[
 f_i:C_i\longrightarrow M^{\mathrm{ss}},\qquad
 \pi|_{X_i}=f_iq_i.
\]
Let $U_i=f_i^{-1}(M^{\mathrm{st}})$. It is open in $C_i$ and
\[
 q_i^{-1}(U_i)=X_i\cap R^{\mathrm{st}}.
\]
The restricted map $U_i\to M^{\mathrm{st}}$ is injective on
closed points: two points with the same image represent the same
stable orbit, and this orbit is a single fiber of $q_i$.
Thus it is quasi-finite by Lemma~\ref{qc:degree-one}. If
$U_i\ne\varnothing$, then $\dim U_i=n_i\le N$.

The finitely many images of the $U_i$ cover the closed points of
$M^{\mathrm{st}}$. This variety is irreducible, so at least one
image is dense. Fix that index and write
\[
 C=C_i=\A^N,\qquad U=U_i,\qquad D=C\setminus U.
\]
Indeed, dominance and quasi-finiteness give $n_i=N$. The same
lemma gives a field isomorphism induced by $f_i$,
\begin{equation}\label{qc:birational-cell}
 K=\C(M^{\mathrm{st}})\xrightarrow{\ \sim\ }\C(C).
\end{equation}

We now bound the dimension of the whole closed subset $D$.
Take the finitely many families $F_j:T_j\to R$ from
Proposition~\ref{qc:boundary-families}. The inverse image
$T_{ji}=F_j^{-1}(X_i)$ is locally closed in $T_j$, and
\[
 q_iF_j:T_{ji}\longrightarrow C
\]
is a morphism with image in $D$. These images cover all closed
points of $D$. To verify this, choose a point of $D$ and an orbit
in its $q_i$-fiber. This is a nonstable indecomposable orbit and
meets some $F_j(T_j)$. Since $X_i$ is invariant, that representative
also lies in $X_i$ and hence comes from $T_{ji}$.
The closures of these finitely many constructible images therefore
cover $D$. The dimension of an image is at most that of its source,
so
\begin{equation}\label{qc:boundary-codimension}
 \dim D\le3m-5,\qquad
 \codim_C D\ge(4m-7)-(3m-5)=m-2\ge2.
\end{equation}
If $D$ is empty, the same purity conclusion below holds directly.

The morphism $f_i|_U$ pulls back $\beta$ to an element of
$\Br(U)[2]$. By \eqref{qc:purity} and
\eqref{qc:boundary-codimension}, this element is zero.
At the generic point its value is the pullback of $\beta_K$
through the field isomorphism \eqref{qc:birational-cell}.
It is nonzero by Proposition~\ref{qc:quaternion}. This is the
required contradiction.
\end{proof}

\begin{corollary}\label{qc:rosenlicht-cells}
For $m\ge4$, there is no finite invariant locally closed partition
of $R_{\mathrm{ind}}$ with geometric quotient varieties all of
which admit finite decompositions into locally closed affine
spaces.
\end{corollary}

\begin{proof}
Suppose $q_i:X_i\to Y_i$ are such quotients. First descend
$\pi|_{X_i}$ to $f_i:Y_i\to M^{\mathrm{ss}}$ by
Lemma~\ref{qc:descent}, and then restrict $f_i$ to each affine
cell $C\subseteq Y_i$. Its stable inverse image is open in $C$,
and the resulting map to $M^{\mathrm{st}}$ is injective on closed
points. One of these finitely many maps is dominant and identifies
the two function fields, exactly as above. For the boundary
dimension estimate restrict each family $F_j$ to
\[
 F_j^{-1}(X_i)\cap(q_iF_j)^{-1}(C).
\]
This is locally closed, and its image in $C$ has dimension at most
$3m-5$. The images cover the nonstable boundary in $C$ by the
same orbit argument. Equations \eqref{qc:boundary-codimension}
and \eqref{qc:purity} again contradict
Proposition~\ref{qc:quaternion}.
\end{proof}

\section{Separating families for Schur roots}

We prove Theorem~\ref{qc:families-main} and the more precise
generic degree bound that implies it. Let $Q_0$ and $Q_1$ denote
the vertices and arrows of $Q$, and let $s(a),t(a)$ be the source
and target of an arrow. Delete vertices where $\alpha_i=0$ and put
\[
 R_\alpha=\prod_{a\in Q_1}
  \Hom(\C^{\alpha_{s(a)}},\C^{\alpha_{t(a)}}),\qquad
 G_\alpha=\prod_{i\in Q_0}\GL_{\alpha_i},\qquad
 P_\alpha=G_\alpha/\Gm.
\]
The copy of $\Gm$ consists of common scalar matrices. The brick
locus $B\subseteq R_\alpha$ is nonempty and open. In fact,
endomorphisms are the kernel of the linear map
\[
 (f_i)_i\longmapsto
 (f_{t(a)}A_a-A_af_{s(a)})_{a\in Q_1}.
\]
Its entries are polynomial in the arrows, and maximal rank is an
open condition. The identity endomorphism always spans a line in
the kernel; the brick condition is that the kernel has dimension
one. Over $B$ this kernel is a line bundle trivialized by the
identity. Thus the stabilizer group scheme is exactly the common
scalar group, and the $P_\alpha$-action is free.

The quotient algebraic space $B/P_\alpha$ has a nonempty open
subspace which is a scheme. Choose a nonempty affine open variety
$M$ there, and let $X$ be its inverse image in $B$. Then
\begin{equation}\label{qc:generic-torsor}
 X\longrightarrow M
\end{equation}
is a $P_\alpha$-torsor; see also the quotient construction in
\cite[proof of Proposition~7.9]{qc:Scavia20}.
The space $M$ is irreducible because $B$
is a nonempty open subset of the affine space $R_\alpha$.
Write $K_\alpha=\C(M)$. The central extension
\[
 1\longrightarrow\Gm\longrightarrow G_\alpha
 \longrightarrow P_\alpha\longrightarrow1
\]
assigns a Brauer class $\beta_\alpha\in\Br(K_\alpha)$ to the
generic torsor. It is the class of the scalar gerbe of the generic
representation. Scavia's generic-index theorem states that
\begin{equation}\label{qc:generic-index}
 \ind(\beta_\alpha)=\gcd_i\alpha_i=h
\end{equation}
for every Schur root \cite[Proposition~7.5]{qc:Scavia20}.

\begin{proposition}\label{qc:degree-bound}
Let an actual representation family over an irreducible variety
$T$ have a dominant generically finite class map to $M$.
If $L=\C(T)$, then
\[
 h\mid[L:K_\alpha].
\]
\end{proposition}

\begin{proof}
At the generic point of $T$, the vector bundles of the family
become finite-dimensional $L$-vector spaces. Choose bases at the
vertices. The resulting arrow matrices give an $L$-point of $X$
above the generic class point in $M$. Thus the pullback of
\eqref{qc:generic-torsor} has a point and is a trivial torsor.
Its scalar Brauer obstruction vanishes:
$\beta_\alpha|_L=0$.

Let $D_\alpha$ be the central division algebra representing
$\beta_\alpha$. By \eqref{qc:generic-index} its degree is $h$
and $\dim_{K_\alpha}D_\alpha=h^2$. Since $L$ splits its class,
\[
 D_\alpha\otimes_{K_\alpha}L\cong\Mat_h(L).
\]
The column space $L^h$ is therefore a left $D_\alpha$-module.
A finite-dimensional module over a division algebra is free;
choosing a maximal linearly independent list gives a basis by the
usual elimination argument. If its rank is $r$, comparison of
$K_\alpha$-dimensions yields
\[
 h[L:K_\alpha]=\dim_{K_\alpha}L^h
     =r\dim_{K_\alpha}D_\alpha=rh^2.
\]
Consequently $[L:K_\alpha]=rh$, as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{qc:families-main}]
Suppose finitely many separating actual families cover all brick
classes. For each family, restrict its parameter space to the open
subset where its class lies in $M$. This condition is open: after
a local trivialization of the vertex bundles it is the inverse
image of the invariant open subset $X\subseteq R_\alpha$.
Each restricted family has a regular class map to $M$. Local
matrix descriptions give this map by \eqref{qc:generic-torsor},
and the maps agree on overlaps since a change of trivialization is
a change of bases.

Take the finitely many irreducible components of these parameter
spaces, with their reduced structures. Their images cover $M$.
Since $M$ is irreducible, at least one component $T$ maps
dominantly to $M$. Its class map is injective on closed points
because the family is separating. Lemma~\ref{qc:degree-one}
therefore gives
\[
 [\C(T):K_\alpha]=1.
\]
Proposition~\ref{qc:degree-bound} says that $h$ divides this
degree, contradicting $h>1$.

A brick is indecomposable, since a nontrivial direct sum would give
a nonscalar projection endomorphism. Hence the same obstruction
applies to a covering of all indecomposable classes. Finally,
the cells in a cellular tree normal form are separating actual
matrix families on affine spaces, by
\cite[Definitions~3.8 and~4.9]{qc:KW19}. A finite such normal form
would be a covering of the excluded kind. This proves the last
assertion as well.
\end{proof}

For an explicit collection of nonprimitive Schur roots, take
$Q_m$ with $m\ge3$ and $\alpha=(n,n)$ with $n\ge2$. Assign to
the first three arrows $I_n$, a diagonal matrix with pairwise
distinct diagonal entries, and a matrix $A=(A_{ij})$ all of whose
entries are nonzero. Set the other arrows equal to zero. An endomorphism
compatible with $I_n$ has the same matrix at both vertices.
Commuting with the diagonal arrow makes that matrix diagonal.
If its diagonal entries are $c_i$, commuting with the third arrow
gives $(c_i-c_j)A_{ij}=0$ for all $i,j$, hence all $c_i$ are
equal. The representation is a brick, and $h=n>1$.
Thus Theorem~\ref{qc:families-main} already applies to
$(Q_3,(2,2))$, while Theorem~\ref{qc:quotient-main} applies to
$(Q_4,(2,2))$.

\phantomsection

\authoraddress
\end{document}